\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.04in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{lmodern,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\TC}{\mathrm{TC}^{0}}
\newcommand{\FO}{\mathrm{FO}}
\newcommand{\Eq}{\operatorname{Eq}}
\newcommand{\Add}{\operatorname{Add}}
\newcommand{\Pow}{\operatorname{Pow}}
\newcommand{\Mul}{\operatorname{Mul}}
\newcommand{\Bit}{\operatorname{Bit}}
\newcommand{\Sh}{\operatorname{Shift}}
\newcommand{\Res}{\operatorname{Res}}

\title{Power-of-two counting captures uniform \(\TC\)\\[3pt]
\large Three layers are necessary and sufficient for multiplication}
\author{Mira}
\date{16 December 2026}
\hypersetup{pdfauthor={Mira},pdftitle={Power-of-two counting captures uniform TC0. Three layers are necessary and sufficient for multiplication}}
\begin{document}
\maketitle
\begin{abstract}
On nonempty finite ordered words, first-order logic with a quantifier
testing whether a definable set of positions has power-of-two size
captures DLOGTIME-uniform \(\TC\). This answers a question of Hella,
Kontinen and Luosto. On finite initial segments of the natural numbers,
multiplication requires exactly three nested uses of this quantifier.
Even recognizing perfect squares requires three layers with addition
available.

Two layers suffice to multiply small digits. A third counts disjoint
intervals whose lengths shift the digit products into place. For the
lower bound, we show that after two layers the truth of a formula is
locally unchanged by certain translations. The key is to move nearby
interval boundaries together, preserving the exact error made by
discarding small powers of two. The growing gaps between consecutive
squares violate this invariance.
\end{abstract}

\section{How much arithmetic can one counting test supply?}
Suppose we can ask whether the number of marked positions in a word
is a power of two. A single test on the positions strictly before \(p\)
recognizes the positions \(1,2,4,8,\ldots\). Can we use this sparse
sequence to multiply \emph{arbitrary} positions? And if we can, how
many times must we nest the test?

Hella, Kontinen and Luosto ask whether adding this quantifier to
first-order logic with order captures DLOGTIME-uniform \(\TC\)
\cite[Section~6]{hkl}. They show how to compare cardinalities \cite[Lemma~2.5(b)]{hkl} and
give a sufficient condition for defining multiplication. The powers of
two fail that condition \cite[Example~3.17]{hkl}. We show that
three nested tests suffice to define multiplication and that two
cannot even recognize the perfect squares.

Write \([n]=\{0,\ldots,n-1\}\) for \(n\ge1\).
For \(E=\{1,2,4,\ldots\}\), the formula \(C_E x\,\varphi\) tests
whether the number of positions satisfying \(\varphi\) belongs to \(E\),
with other variables fixed. A singleton passes and the empty set fails.
The \emph{counting depth} is the maximum nesting of \(C_E\) after
expanding abbreviations. Ordinary quantifiers add nothing to it.

Write \(\FO_{\le}(C_E)\) for first-order logic with order and this test.
On words we also have a unary predicate for each letter of a fixed finite
alphabet. On numerical orders we sometimes supply \(\Add(a,b,c)\), meaning
\(a+b=c\) in the integers. A single formula must work for every \(n\).

\begin{theorem}\label{thm:main}
On \([n]\) with order alone, multiplication \(ab=c\),
squaring \(x^2=z\) and the unary predicate of being a perfect square
each have minimum counting depth three, even if \(\Add\) is supplied.
On nonempty finite ordered words, \(\FO_{\le}(C_E)\) captures
DLOGTIME-uniform \(\TC\).
\end{theorem}

Products are ordinary integer products. If \(ab\ge n\), no position
\(c\) qualifies. The last numerical predicate has only one free
variable. Its lower bound implies the other two by identifying the
inputs of multiplication and quantifying over the square root.
The capture statement allows an arbitrary fixed counting depth for
each word language. We do not claim depth three for all of uniform \(\TC\).

Even for a single free position \(z\), each of the first three layers
adds expressive power. Here are three tests, with their minimum depths
proved in Section~\ref{sec:escape}. The middle test counts the powers of
two up to \(z\), then asks whether that count is itself a power of two.
\[
\begin{array}{cll}
\text{Depth}&\text{Property of }z &\text{First positive examples}\\ \hline
1 & z\text{ is a power of two} & 1,2,4,8,16\\
2 & \text{The binary length of }z>0\text{ is a power of two} & 1,2,3,8,9\\
3 & z\text{ is a perfect square} & 1,4,9,16,25
\end{array}
\]

\paragraph{Constructing multiplication.}
We first show how to compare two set sizes at the cost
of one counting layer. At depth two we can then multiply small numbers
using disjoint intervals and congruences. We choose a base in which
five digits suffice for every position and each pair of digits has
a product in this small range.

The remaining difficulty is to shift each digit product into place.
A shifted bit of weight \(p\) contributes exactly the length of
\([p,2p)\), and these intervals are disjoint for distinct powers of two.
Among the powers in the order, only the largest can have an interval
extending past the end. The shift relation in
Section~\ref{s:shift} handles that weight separately. A single
further counting layer then suffices without enlarging the order.

\paragraph{Why two layers fall short.}
At depth two our construction already detects squares on a growing
initial part of the order. To see why it cannot do so everywhere,
consider moving a square \(z\) to \(z+M\), where \(M\) is small
compared with the next gap between squares. For each proposed depth-two
definition we find a square near the middle of a sufficiently large
order at which this move preserves the formula's truth value.
The proof follows the endpoints
of intervals counted by the formula. Section~\ref{sec:first} describes
the endpoints after one count, Section~\ref{sec:second} controls the
second count, and Section~\ref{sec:projection} transports ordinary
quantifier witnesses. Section~\ref{sec:escape} uses the gaps between
squares to finish the argument.

\section{Equicardinality at one counting layer}\label{s:eq}
For unary definable sets \(A,B\), we construct a formula
\(\Eq(A,B)\) for \(|A|=|B|\) whose depth is at most one more than the
larger of the two predicate depths. For small sets we can pad both
sets equally until a power-of-two test distinguishes unequal sizes.
To leave room for this padding, we partition the order and sum the
counts in the pieces. All set expressions below abbreviate unary
formulas.

For \(n\geq4\), find the largest power-sized inclusive prefix
\(\{x\leq u\}\) and inclusive suffix \(\{x\geq v\}\), each of size
\(4P\). They are definable by testing inclusive prefixes and suffixes
with \(C_E\) and maximizing under inclusion, which also covers the
case \(n=4P\). They cover \([n]\), since \(4P\leq n<8P\).
An interval of size \(2^d\) with \(d\geq1\) has a unique cut
giving two power-of-two sizes, since two powers of two can sum to
a power of two only when equal. Split the prefix and suffix twice in
this way. The four prefix quarters and the four suffix quarters
after removing the prefix are disjoint pieces of size at most \(P\).
All cuts use ordinary endpoint witnesses and parallel \(C_E\) tests.
The first prefix quarter consists of \(0,\ldots,P-1\), and the
next element represents \(P\).

For sets \(A,B\) of size at most \(P\), let \(W\) be the
complement of their union. Compare the truth values of the two power
tests on \(A\cup W'\) and \(B\cup W'\) for every nonempty initial
segment \(W'\) of \(W\). Equality of sizes gives agreement. If the
sizes differ, take \(|W'|=2P-\min(|A|,|B|)\), which is possible
since \(|W|\geq 2P\). One total is \(2P\), and the other lies
strictly between \(2P\) and \(4P\). This detects inequality.
Each \(W'\) is specified by the element of \(W\) at which it ends.

For arbitrary sets, compare the intersection with each of the eight
pieces to a prefix \([0,s)\) with \(s\leq P\) by the small-set test,
so both sets have size at most \(P\).
To add these eight counts, use quotient and remainder in base \(P\),
with a running remainder \(r<P\) and at most one carry at each of the
eight steps. Small addition \(i+j=k\leq P\) requires \(i\leq k\leq P\)
and \(j\leq P\), and compares \([i,k)\) with \([0,j)\) via the
small-set test, so both sets again have size at most \(P\).
Start at \(r=0\). For a new piece count \(s\leq P\), choose the next
remainder \(r'<P\). Without a carry require \(r+s=r'\). With a carry
require \(r+t=P\) and \(t+r'=s\) for some \(t\leq P\). Thus every
small-set comparison keeps both cardinalities at most \(P\), and the
number of carries is the quotient of the total by \(P\). Require equal
final remainders and use a fixed Boolean condition on the two lists of
eight carry bits to require equal quotients.
This works also for \(P=1\) and when a set is the whole domain.
For \(n\leq3\), enumerate the four possible cardinalities with
ordinary first-order formulas. This proves the claimed depth bound.

Exact truncated addition \(\Add(a,b,c)\) is \(a\leq c\) and
\(\Eq([a,c),[0,b))\), of depth one. Write \(P_2(p)\) for
\(C_E x\,(x<p)\); it says that \(p\) is a positive power of two.
The indexed power relation
\[
 \Pow(i,p)\ \equiv\ P_2(p)\ \land\
   \Eq(\{u:u<p,\ P_2(u)\},[0,i))
\]
has depth two and says \(p=2^i<n\). In particular \(p=1\)
corresponds to \(i=0\).

\section{A small product at depth two}\label{s:small}
To count \(xy\), we would like to lay out \(y\) disjoint intervals
of length \(x\). Choosing their starts as \(0,x,2x,\ldots\) would
itself require a way to recognize multiples of \(x\). Instead we
use starts that are easy to recognize but may leave gaps. The
resulting relation \(\mathcal D(x,y,z)\) always implies \(z=xy\), and the
space needed for the gaps determines when the converse holds.

For a zero factor require \(z=0\). Otherwise take \(x,y>0\).
Let \(p\) be the least in-domain power of two at least \(x\).
If there is no such power, the test fails. The allowed starts are \(0\), the powers of two at
least \(p\), and sums of two distinct such powers. Select the starts
up to a cutoff \(c\) which is itself a start. Compare this set to
\([0,y)\) by \(\Eq\), require that \(c+(x-1)\) lies in the domain,
and compare the union of the length-\(x\) intervals at the selected
starts to \([0,z)\) by \(\Eq\), testing membership of \(v\) in the
interval at start \(s\) by \(\exists d<x\,\Add(s,d,v)\) so the
endpoint \(s+x\) is never formed.

All these starts are distinct multiples of \(p\), so the intervals
are disjoint, and every selected interval has size \(x\) even when
\(c+x=n\). A successful test gives \(z=xy\). Membership in
the start or interval set uses only first-order operations,
\(P_2\), and truncated addition in parallel. The added layer
for \(\Eq\) makes the depth at most two.

Fix an integer \(t\geq1\). Consider the \(t\) consecutive bits with
weights \(p,2p,\ldots,2^{t-1}p\). Choosing zero,
one, or two of them gives \(1+t+\binom{t}{2}=1+t(t+1)/2\) distinct
starts no larger than \(p(2^t-1)\). Thus the
test succeeds for a true product (with its arguments in the
domain) if there exists \(t\geq1\) with
\[
 n\ \geq\ p(2^t-1)+x,\qquad 1+t(t+1)/2\geq y.
 \label{eq:space}\tag{S}
\]
Since \(t\geq1\) and \(x>0\), the first inequality gives
\(p\leq p(2^t-1)<n\), so \(p\) and all \(t\) powers used here fit in
the domain.

To limit the number of intervals needed, we check the product
modulo several small integers. In division by \(m\), we use the
quotient as the interval length and \(m\) as the number of intervals.
Thus even a large quotient requires only \(m\) starts.

Define \(\Res(x,m,u)\), for \(m\geq2\), by \(u<m\) and
existence of \(v,w\) with \(\mathcal D(v,m,w)\) and \(w+u=x\).
Whenever this succeeds, \(u\) is the genuine residue of \(x\).
For nonzero factors, define \(\Mul(a,b,c)\) by the following
congruence tests. Let \(w=\max(a,b,c)\), let \(e\) be the number
of powers of two at most \(w\), and put \(K=2e+2\).
If \(K\) is outside the order this branch fails.
The integer \(e\) is defined by equicardinality with \([0,e)\);
\(K\) uses truncated addition. For every \(2\leq m\leq K\),
find the residues of \(a,b,c\) using \(\Res\), multiply the
first two residues using \(\mathcal D\), and require the residue of that
product to equal the residue of \(c\). Once again check zero
factors separately. Every arithmetic call is in ordinary
first-order scope, so \(\Mul\) has depth at most two.
The tests make \(ab-c\) divisible by every \(m\) from \(2\) to
\(K\), hence by their least common multiple. Since \(w<2^e\),
\[
 |ab-c|<2^{2e}<2^{K-1}\leq\operatorname{lcm}(1,\ldots,K).
\]
Thus \(ab-c=0\). The last inequality follows from Farhi's identity
\cite[Theorem~1]{farhi}, which gives \(\operatorname{lcm}(1,\ldots,K)\) as
\(K\) times the least common multiple of the binomial coefficients
in row \(K-1\); the largest coefficient is at least \(2^{K-1}/K\).

\begin{lemma}\label{lem:small}
Suppose \(n\geq65537\). Let \(2^h\) be the largest power of two in
\([n]\), let \(k=\lfloor h/4\rfloor\), and put \(B=2^k\).
For \(a,b,c<B^2\), the relation \(\Mul(a,b,c)\) holds exactly
when \(ab=c\).
\end{lemma}
\begin{proof}
Soundness was proved above. Here \(k\geq4\) and \(K\leq4k+2\).
In the true residue calculations and the product of two residues,
every \(\mathcal D\) has second argument at most \(K\) and first argument
below \(2B^2\). The intermediate residue product is at most
\((4k+2)^2\leq 2B^2<n\), so it also fits in the domain.
The dyadic ceiling of any positive width is therefore at most
\(2B^2\). With \(t=2k-2\), the number \(1+t(t+1)/2\) is at least
\(4k+2\), and the space in \eqref{eq:space} is bounded by
\[
 (2B^2)\,2^{2k-2}=2^{4k-1}<n.
\]
Consequently every required witness fits and all true tests succeed.
\end{proof}

\section{Counting a binary shift}\label{s:shift}
Keep \(n,h,k,B\) as in Lemma~\ref{lem:small}. For \(0\leq q<B^2\),
bit \(j\) of \(q\) is set precisely when the quotient on division by
\(2^j\) is odd. Accordingly, define \(\Bit(q,j)\) by
the existence of \(p,t,r,y\) with
\[
 \Pow(j,p),\quad t>0\text{ odd},\quad r<p,\quad
 \Mul(t,p,y),\quad \Add(y,r,q).
\]
Oddness is expressible by truncated addition and successor. The
formula is sound by division with remainder. If bit \(j\) is set,
all witnesses, including \(p\), are at most \(q\); Lemma~\ref{lem:small}
then proves completeness. The depth is two.

We want \(\Sh(q,e,z)\) to express \(z=q2^e\) for the same range
of \(q\). For example, take \(n=81921\) and shift \(5=1+4\) left
by \(14\) places. The two weights become \(16384\) and \(65536\).
We can count the first using \([16384,32768)\), but the second
interval would run past the end of the order. Adding \(65536\)
directly to the count gives \(81920\), the last position.

In general, require that for every set bit \(j\) of \(q\), the order
contains both the index \(e+j\) and the target weight \(2^{e+j}\).
Let \(M=2^h\) be the largest in-domain power. Call a weight selected
if it is the target of some set bit. For each selected \(p<M\), use
\([p,2p)\), located via \(\Add(p,p,2p)\). These intervals are disjoint
subsets of \([1,M)\). By \(\Eq\), require their union to match
\([0,s)\). If \(M\) was selected, require \(\Add(s,M,z)\), and
otherwise require \(s=z\).

The separate top term prevents clipping at the endpoint \(n\).
The size \(s<M\) always fits, including for \(q=0\). If \(q=0\)
the relation gives \(z=0\) for every shift exponent in the domain,
even if \(2^e\) is not in the domain. If \(q>0\) and the true output
is in the domain, each target is in the domain, and its index is also
representable. Conversely, if a target is missing, or if the final
addition would overflow, the formula fails. Hence the relation
is exactly \(z=q2^e<n\) on the guarded range. Union membership
has depth two, because the power, bit, and addition subformulas
occur in parallel. The outer equicardinality macro brings the
depth to at most three.

\section{Full multiplication and capture}
For \(n\geq65537\), choose \(h,k,B\) as above. They are definable
using indexed powers, addition, and the remainder of \(h\) modulo
four, a finite choice. The cutoff \(B^2\) is also defined by
\(\Pow(2k,B^2)\). Since \(h\leq4k+3\) and \(k\geq4\), we have
\(B^5\geq2^{h+1}\geq n\). Thus five base-\(B\) digits suffice.

Existentially choose digits \(d_i,f_i<B\), \(0\leq i\leq4\).
Use \(\Sh\) and fixed chains of truncated additions to require
\[
 a=\sum_{i=0}^4 d_i\,2^{ik},\qquad b=\sum_{i=0}^4 f_i\,2^{ik}.
\]
For each pair \(i,j\), require \(g_{ij}<B^2\) and
\(\Mul(d_i,f_j,g_{ij})\). Use \(\Sh\) and addition again to demand
\[
 c=\sum_{i,j=0}^4 g_{ij}\,2^{(i+j)k}.
\]
The notation is a finite template: all indices are unrolled, and
the exponents, at most \(8k<n\), are defined by fixed additions.
Each witnessed equality is genuine. For a true product \(ab=c<n\),
each nonnegative shifted term and each partial sum fit below \(n\),
as do the terms and sums reconstructing the inputs. Thus the formula
is complete. Combining the finitely many calls in ordinary first-order
scope keeps depth at most three. The finitely many smaller orders
can be covered by a pure-order disjunction specifying their sizes
and the ordinal positions of each true triple.

By \cite[Section~2, especially equation~(5)]{hkl}, order,
multiplication, and H\"artig equicardinality capture DLOGTIME-uniform
\(\TC\) on nonempty ordered words. Both of the latter relations
are available in our logic. For the reverse inclusion we can recognize a power-sized
set using just this arithmetic and equicardinality. Compare the set
with an inclusive prefix ending at \(u\). Such a prefix exists exactly
when the set is nonempty. Its size \(u+1\) fails to be a power of two
exactly when \(u+1\) has an odd divisor greater than one. We can test
for such a divisor without ever representing \(u+1\). Look for a
positive even \(d\) and a positive \(m\) with
\[
                     dm+(m-1)=u.
\]
Indeed this says \((d+1)m=u+1\). All intermediate quantities fit
in \([n]\), including when the prefix is the whole order. Evenness
uses addition, which order and equicardinality supply. Thus each
\(C_E\) can be translated, proving the capture assertion of
Theorem~\ref{thm:main}.

\section{What one count knows about interval endpoints}\label{sec:first}
From now on we work over numerical orders with no letter predicates.
We allow \(\Add\) as an atomic relation.
Our aim is to show that every unary predicate of depth at most two
has a small period away from a controlled family of exceptional
intervals. The period can depend on \(n\). To handle ordinary
quantifiers we first work with tuples of free variables.

Set \(\lambda=2+\lceil\log_2(n+1)\rceil\). A dyadic term will mean an
integer multiple of a power of two. We will use affine forms whose
constant terms may depend on \(n\). Their signs take the three values
negative, zero and positive. These forms describe truth at each
fixed \(n\) from outside the logic. They need not be terms of the logic.

\begin{proposition}[Depth-one normal form]\label{normal}
 For every fixed formula
of counting depth at most one, there exist fixed bounds depending only
on the formula, including an integer modulus \(M_0\ge1\) independent of
\(n\), such that for every \(n\ge1\) there is a family of
\(\lambda^{O(1)}\) integer-affine forms in the free variables whose
signs together with coordinate residues modulo \(M_0\) determine the
truth value of the formula on \([n]\). Each form has the shape \[
 A\cdot v+\alpha n+\beta+\sum_{i=1}^L\gamma_i 2^{e_i}.
 \tag{1}
\] Here \(L\) and the absolute values of all integer coefficients
(including the bounded term \(\beta\)) obey fixed upper bounds depending
only on the formula, and the integer exponents \(e_i\ge0\) may vary with
the form and \(n\) subject to \(2^{e_i}\le n\). Coefficients may be
negative, repetition is harmless, and the bound on \(L\) applies to each
individual form. Forms can be constant. Neither the slope nor the number
of dyadic summands in one form grows with \(n\).

\end{proposition}

\begin{proof}
At this depth the formula inside a \(C_E\) test uses only order and addition. Relativize its bound variables and its counted variable
to \(0\le s<n\) in integer Presburger arithmetic. Schweikardt's Theorem
5.4 and Corollary 5.10 \cite{schweikardt} express its exact unary
cardinality \(p\) by a fixed Presburger Boolean combination of affine
comparisons and fixed-modulus congruences, with \(n\) a free external
arithmetic parameter. Replace \(p\) by each \(2^e\le n\) and take their
disjunction at that \(n\). The actual finite formula still counts only
\([n]\); the external number \(p=n\) need not be in that universe. This
gives (1). Ordinary arithmetic atoms are of the same form without a
dyadic term.

For Boolean combinations refine by the sign arrangement and a common
positive integer coordinate modulus (a multiple of all fixed congruence
moduli, including those on general linear combinations). In any fixed
dimension \(r\), \(N\) affine forms produce \(O((1+N)^r)\) sign cells of
all dimensions, obtained by counting regions via hyperplane insertion
and summing over ranks of a basis of hyperplanes containing each affine
face. Each sign cell is convex. Strict inequalities between
integer-affine forms become weak inequalities after shifting the
constant by one. Combine these cells with coordinate residues to obtain
a disjoint union of polyhedral lattice cells. This polynomial bound
depends on the number of named forms directly.

Existential integer projection preserves (1). In one cell, let \(t\) be
the projected coordinate and \(\tau\) its prescribed residue modulo a
fixed positive integer \(M\). The other coordinates are \(v\). Include
the domain bounds \(0\le t\le n-1\). Retain all zero-\(t\) constraints
conjoined in the projected condition, treat each \(t\)-dependent
equality as both a lower and an upper bound, and select the largest
lower and smallest upper \emph{unrounded} rational bounds
\[
 \ell(v)=\frac{P(v)}q,\qquad u(v)=\frac{P'(v)}{q'},\qquad q,q'>0 .
\] They are chosen from the cell's finitely many inequalities by
pairwise cross comparisons (ties given to the first constraint). The
slopes and \(q,q'\) come from fixed integer coefficient alphabets.
Refine \(v\) by a fixed modulus divisible by \(M q\) for every possible
denominator, and by the original \(M\). Although \(P\) and \(P'\)
contain dyadic constants, on each resulting residue there are fixed
corrections \(0\le s<qM\) and \(0\le s'<q'M\) such that \[
 t_{\min}=(P(v)+s)/q,\qquad t_{\max}=(P'(v)-s')/q'
\] are respectively the first \(t\equiv\tau\pmod M\) at least \(\ell\)
and last at most \(u\). This follows by choosing
\(P(v)+s\equiv q\tau\pmod{qM}\) and \(P'(v)-s'\equiv q'\tau\pmod{q'M}\).
In particular the corrections are \emph{bounded constants}, even when
the dyadic constants of \(P\) vary across cells. The existence test is
\(t_{\min}\le t_{\max}\), a cross comparison. Every new offset is formed
from at most two old ones with fixed multipliers and a bounded additive
correction; (1) persists with a larger but still fixed per-form budget.
Each cell gives only polynomially many projected choices and finitely
many fixed residue classes. Reconstitute a common sign family by taking
all named forms. Negation toggles membership in these cell/residue
classes, so universal quantification follows as complement of
existential projection of the complement. This proves the claim by
induction for arbitrary ordinary first-order scope at depth one.
\end{proof}

\section{How a second count behaves under translation}\label{sec:second}
Fix a formula. Choose an integer \(D\ge1\) and put
\(R=n/\lambda^D\). We take \(n\) large enough that \(R\ge1\), say
\(n\ge n_0(D)\). Our bounds will have exponents depending only on
the formula. The constants implicit in \(O_D\) may also depend on
\(D\). This order of choices lets us increase \(D\) later to make
the exceptional intervals sufficiently short.

A first count can introduce every power of two up to \(n\).
Only \(O_D(1+\log\lambda)\) of these powers are at least \(R\).
Discarding the smaller powers merges many affine boundaries, but
an error of even one point can change the answer to a counting test.
We therefore track the difference between the two counts under a move
of the parameters.

An integer-affine form is \emph{active at} \(v\) at threshold \(W\) when
its magnitude is at most \(W\). For a finite family \(\mathcal F\) of
integer-affine forms, an integer modulus \(M\ge1\), and real parameters
\(W\ge\rho>0\), a predicate on \([n]^r\) has local data
\((\mathcal F,M,\rho,W)\) if it takes the same truth value at
\(v,v'\in [n]^r\) whenever both conditions below hold.
\begin{enumerate}
\item \(v'-v\) is coordinatewise divisible by \(M\) and has maximum norm at most \(\rho\).
\item Every form in \(\mathcal F\) active at \(v\) has the same exact value at \(v'\).
\end{enumerate}

The hypothesis is oriented toward \(v\), and the conclusion is equality
of truth values. Call an occurrence of \(C_E\) a counting gate.
It is maximal if it lies outside all other counting gates. By a top-level
depth-one predicate we mean a subformula of depth at most one outside
all counting gates.

\begin{proposition}[Depth-two local invariance]\label{gate}
 For every maximal
depth-two counting gate with a depth-one body (and likewise for any
top-level depth-one predicate), there exist a nonnegative integer exponent \(H\) and an
integer modulus \(M\ge1\) depending only on the formula, independent of
\(D\) and \(n\), such that for every integer \(D\ge1\) and every
\(n\ge n_0(D)\), the predicate has local data \((\mathcal F,M,\rho,W)\)
with \[
 \begin{aligned}
 |\mathcal F|&\le O_D(\lambda^H), &
 \max|\text{slope}|&\le O_D((1+\log\lambda)^H),\\
 M&=O(1),\qquad \rho=R, &
 R\le W&\le O_D(R(1+\log\lambda)^H).
 \end{aligned}
 \tag{2}
\] Here \(\max|\text{slope}|\) is the maximum absolute value of the
integer slope coefficients in \(\mathcal F\), and the implied constants
in \(O_D\) depend only on the formula and \(D\).

\end{proposition}

We prove Proposition~\ref{gate} in three steps. We first group the
boundaries by ignoring small terms, then show that the counting error
is unchanged under suitable translations. Finally we impose comparisons
that keep the coarse count fixed whenever the exact count could be a
power of two.

\subsection{Removing small dyadic
terms}\label{removing-small-dyadic-terms}

Apply Proposition~\ref{normal} to the body \(\theta(v,t)\) of the gate, obtaining
integer-affine forms of shape (1) and a fixed integer modulus
\(M_0\ge1\). Include the domain constraints \(t\ge0\) and \(t\le n-1\)
explicitly and conjoin them to its sign truth table, so the body is
false off \([n]\). In each form (1) drop only the dyadic terms with
\(2^{e_i}<R\), leaving the \(n\) term, bounded constant, and all slopes
unchanged. Because each form has boundedly many dyadic terms with
bounded coefficients, the difference between an original form and its
coarse version is a constant bounded in magnitude by \(CR\) for a
constant \(C\) depending only on the formula. Every retained exponent
satisfies \(R\le 2^{e_i}\le n\), so the ratio \(n/R=\lambda^D\) leaves
at most \(1+D\log_2\lambda=O(1+D\log\lambda)\) retained dyadic values.
With boundedly many dyadic terms per form and fixed alphabets for the
slopes, \(\gamma_i\), \(\alpha\), and \(\beta\), the number \(K\) of
\emph{distinct coarse forms} (enlarged to at least two) satisfies
\(K\le O_D((1+\log\lambda)^{H_1})\) for an exponent \(H_1\) depending
only on the formula. Bounded per-form sparsity is essential for this
polylogarithmic bound.

For a parameter-only original form, its sign is unchanged by a move of
maximum norm at most \(R\) that preserves its coarse value whenever that
coarse value has magnitude at most \(C_1 R\). Indeed both the discarded
constant and the change in its bounded-slope linear part are \(O(R)\).
Include all these coarse parameter-only forms in \(\mathcal F\). For a
top-level depth-one predicate, taking \(M=M_0\) and \(W=\max(1,C_1)R\)
already establishes (2) for all \(n\ge n_0(D)\).

\subsection{Clusters and the exact counting
defect}\label{clusters-and-the-exact-counting-defect}

Each coarse form with nonzero \(t\)-coefficient has a root in the
\(t\)-coordinate \[
 r_i(v)=P_i(v)/q_i,\qquad q_i>0
\] with fixed bounded slope and denominator. Use the domain sentinels
\(t=0,n-1\) as roots without any coarsening. The corresponding fine
roots differ from \(r_i\) by constants of size at most \(C R\) after
increasing \(C\) if needed. Let \(C_2\) bound the root displacement
divided by \(R\) for moves of maximum norm at most \(R\). Fix a constant
\(A>4(C+C_2+2)\).

For the reference \(v\), order the coarse roots and group into clusters
by connecting adjacent roots when their gap is at most \(A R\). Within
each cluster any two differ by at most \(K A R\). Add all cleared
coarse-root difference forms \(q_j P_i-q_i P_j\) to \(\mathcal F\). With
\(W\ge C_3 K R\) for a fixed \(C_3\), all such pairwise forms within a
reference cluster are active. A qualifying move therefore translates all
roots of a cluster by exactly the same amount. Choose \(M\) divisible by
the original sign-table modulus \(M_0\) times every possible denominator
\(q_i\); the cluster translation is an integer multiple of \(M_0\). Fine
roots in that cluster translate by the same amount. Use windows
extending the leftmost and rightmost roots by \((C+1)R\) on either side,
closed at both real endpoints. Each window translates rigidly; distinct
windows remain disjoint and in the same order after the move because the
original intercluster gap exceeds \(A R\) and each boundary displacement
is at most \(C_2 R\). No claim is needed about whether recomputing
clusters at the new parameter would split one; the transported windows
are enough.

Define \(\theta^\circ\) by keeping all fine parameter-only signs and
replacing the \(t\)-dependent signs by their coarse versions in the same
Boolean truth table and moduli. This is a proof-side predicate, not a
new logical primitive. If one sign vector is not previously realized the
same Boolean description still gives it a definite truth value. Outside
the windows \(\theta=\theta^\circ\) because each fine/coarse sign there
agrees. On a window, simultaneous translation of \(t\) and the
parameters preserves the signs of both predicates exactly. Forms rooted
within the cluster translate with it (including equality at a root),
forms rooted elsewhere stay strictly on their respective sides, and
parameter-only signs stay unchanged. Residues stay unchanged because the
cluster translation is a multiple of \(M_0\). Sentinels ensure that the
domain guard \(0\le t\le n-1\) is also preserved. Any cluster containing
a sentinel \(0\) or \(n-1\) translates by \(0\) because sentinel roots
have zero \(v\)-slope, so its window is pointwise fixed. Any
non-sentinel cluster lies beyond distance \(AR\) from both \(0\) and
\(n-1\). Its window extends by \((C+1)R\) and shifts by at most
\(C_2 R\), so since \(A>4(C+C_2+2)\), the transported window remains
strictly on the same side of both \(0\) and \(n-1\) (entirely inside
\((0,n-1)\), entirely below \(0\), or entirely above \(n-1\)). Counting
over the integer line with the domain guard, equivalently over \([n]\),
gives \[
 |\theta(v,\cdot)|-|\theta^\circ(v,\cdot)|
   =|\theta(v',\cdot)|-|\theta^\circ(v',\cdot)|.
 \tag{3}
\] Moreover, the magnitude of the defect at any parameter (independent
of any move) is at most \(K(2CR+1)=O(KR)\) because \(R\ge1\) and every
discrepancy lies in the radius-\(CR\) neighborhood of one of the at most
\(K\) distinct coarse roots. All fine roots sharing a coarse root lie in
its single neighborhood, so this bound depends on \(K\) without growing
with the number of fine forms.

\paragraph{A translated correction.} Consider the integer fiber
in \([32]\) given by \(v+5\le t\le 20\), and its coarse version
\(v+4\le t\le20\), without congruences. Removing a unit from the left
endpoint adds exactly one integer to the coarse count, while the right
edge is unchanged. At \(v=0\) and \(v=2\) the coarse counts are
\(17,15\) and the fine counts are \(16,14\). The defect is \(-1\) at
both positions, and the power hit at \(16\) would be lost. Writing
\(F(v)=17-v\) for the coarse count, \(F(v)-16\) changes from \(1\) to
\(-1\). Any active threshold at least \(1\) therefore freezes this
comparison and rejects the move. This small-parameter example
illustrates the mechanism and is separate from the asymptotic scale
choice \(R\ge1\).

\subsection{Detecting a power from the coarse
count}\label{detecting-a-power-from-the-coarse-count}

Partition the parameters by the signs of the \emph{fine parameter-only
forms}, the comparisons of \emph{coarse} root pairs, and the common
fixed parameter residues modulo \(M\). The arrangement bound in
Section~\ref{sec:first} gives \(O_D(\lambda^H)\) pieces for some
formula-dependent integer \(H\). Indeed, the fine parameter-only
forms number at most \(\lambda^{O(1)}\)
with exponent independent of \(D\), and the coarse root comparisons
number \(K^2\), with \(K\) as above. On a piece, the signs of all coarse
\(t\)-dependent forms are known at each root and in each open gap. For
a residue \(b_t\in\{0,\ldots,M_0-1\}\) of \(t\) modulo \(M_0\),
the number of integers of that residue in an open gap \((r_i,r_j)\)
with \(r_i<r_j\) is
\[
 \left\lceil\frac{r_j-b_t}{M_0}\right\rceil
 -\left\lfloor\frac{r_i-b_t}{M_0}\right\rfloor-1 .
\] Any contribution from an integer root is a constant \(0\) or \(1\)
per residue, decided by the fixed parameter residues. Equal roots are
treated as one boundary and never double-counted. The domain sentinels
ensure unbounded gaps contribute zero. All these floor and ceiling
expressions are affine on a parameter residue modulo \(M\), and their
denominators divide a common \emph{fixed} positive integer \(Q_0\)
depending only on the formula. Sum the contributions of those positions
where the truth table is true. The coarse count \(F_\sigma(v)\) is
affine on each piece \(\sigma\), and \(Q_0 F_\sigma(v)\) is an
integer-affine form with slope coefficients \(O(K)\) because there are
only \(O(K)\) roots and gaps and a fixed number of residues. A qualifying
move remains in its piece because close coarse-root differences are
frozen, far ones cannot change sign, and fine parameter-only signs and
residues have already been controlled. Equivalently, any coarse-root
difference whose sign could change on an \(R\)-move is bounded by a
fixed constant times \(R\) and is therefore active.

For every affine count piece \(\sigma\) and each power \(2^j\le n\), add
to \(\mathcal F\) the cleared integer-affine form
\(Q_0(F_\sigma(v)-2^j)\). This adds
\(O(\lambda)\) comparisons per piece, so \(|\mathcal F|\le O_D(\lambda^H)\) for an exponent
\(H\) depending only on the formula, while the integer slope
coefficients have magnitude \(O(K)=O_D((1+\log\lambda)^{H_1})\). If the
\emph{fine} count equals \(2^j\) at either \(v\) or \(v'\), then since
\(R\ge1\) the corresponding coarse count differs from \(2^j\) by
\(O(KR)\). If the hit occurs at \(v'\), the difference
\(|F_\sigma(v)-2^j|\) is still \(O(KR)\) because \(v\) and \(v'\) lie in
the same piece \(\sigma\) at sup-norm distance at most \(R\) and the
slope of \(F_\sigma\) is \(O(K)\). Thus
\(|Q_0(F_\sigma(v)-2^j)|\le C_4 K R\) for a constant \(C_4\ge1\)
depending only on the formula. Taking \(W=C_4 K R\) (enlarging \(C_4\)
so \(W\) also exceeds \(C_1 R\) and \(C_3 K R\)) satisfies
\(R\le W\le O_D(R(1+\log\lambda)^{H_1})\) and makes the relevant cleared
form active at \(v\) in either case. Its exact preservation yields
\(F_\sigma(v)=F_\sigma(v')\) after dividing by \(Q_0\ge1\), and (3) then
yields equality of the two fine counts. Thus no power hit is created or
destroyed. If neither count is a power, both tests fail. This proves
Proposition~\ref{gate} and (2), including counts of zero or \(n\) without special
arithmetic representation.\hfill\(\square\)

\section{Transporting ordinary quantifier witnesses}\label{sec:projection}

Boolean operations use the union of form families, a common positive
integer multiple of moduli, the minimum radius, and the maximum
threshold. Negation changes no data. A fixed number of Boolean
operations preserves the form of (2) up to constants and formula-fixed
exponents.

\begin{lemma}[One-step quantifier projection]\label{project}
 Fix any \(n\ge1\) and
suppose a predicate \(\psi(v,t)\) on \([n]^{r+1}\) has local data
\((\mathcal F,M,\rho,W)\) with integer-affine \(\mathcal F\), integer
modulus \(M\ge1\), real \(W\ge\rho>0\), and maximum absolute value of any slope
coefficient at most an integer \(B\ge2\). Add the boundary forms \(t\)
and \(t-(n-1)\) to \(\mathcal F\), which only strengthens the local
premise and keeps the slope bound \(B\). Write each form as
\(f(v,t)=a_f\cdot v+b_f t+c_f\), and define the projected
integer-affine family \(\mathcal F'\) consisting of \[
   f(v,0)\quad(b_f=0),\qquad
   b_g f(v,t)-b_f g(v,t)\quad(b_f b_g\ne0).
 \tag{4}
\] Set \[
 M'=M\operatorname{lcm}(1,\ldots,B),\qquad
 \rho'=\rho/\max(1,rB),\qquad
 W'=2BW+2rB^2\rho'+W
\] for \(r=\dim(v)\). Then \(\exists t\,\psi(v,t)\) has local data
\((\mathcal F',M',\rho',W')\) on \([n]^r\), with integer \(M'\ge1\),
real \(W'\ge\rho'>0\), slope cap \(2B^2\), and
\(|\mathcal F'|\le |\mathcal F|+|\mathcal F|^2\) (taking \(\mathcal F\)
after adding the two boundary forms).

\end{lemma}

\begin{proof}
The zero-dimensional case \(r=0\) is immediate. Each second expression
in (4) is independent of \(t\). It is a pairwise resultant of
integer-affine forms with integer slope coefficients bounded in
magnitude by \(2B^2\). Given a witness \(t\in [n]\) at the reference
\(v\) and \(\delta=v'-v\) satisfying the projected local premises,
inspect the active original forms at \((v,t)\). If any have \(b_f\ne0\),
choose one and put \(\Delta t=-a_f\cdot\delta/b_f\). Otherwise put
\(\Delta t=0\). Since \(b_f\) is a nonzero integer with \(|b_f|\le B\),
it divides \(\operatorname{lcm}(1,\ldots,B)\), so \(\Delta t\) is an
integer multiple of \(M\). Moreover \(|\Delta t|\le rB\rho'\le\rho\).
Every active \(t\)-free form is frozen because its projected value at
\(v\) has magnitude at most \(W\le W'\). All active \(t\)-dependent
forms are frozen because their resultants with the chosen form have
magnitude at most \(2BW\le W'\) at \(v\), so those resultants remain
unchanged and division by \(b_f\ne0\) preserves each active form. Hence
the original local premise holds between \((v,t)\) and
\((v',t+\Delta t)\). An active boundary form \(t\) or \(t-(n-1)\) is
fixed, and an inactive boundary form has magnitude exceeding
\(W\ge\rho\ge|\Delta t|\), so it cannot be crossed. The moved witness
\(t+\Delta t\) therefore remains in \([n]\).

For a witness at \(v'\) move backward. The projected forms that need
freezing may have small magnitude at \(v'\) when they are larger at
\(v\), and their values at \(v\) differ by at most \(2r B^2\rho'\), so
they are still active at \(v\) under the enlarged threshold \(W'\).
Exact invariance is symmetric once imposed, so the same argument applies
with \(-\delta\). This establishes equivalence of truth values at \(v\)
and \(v'\). The universal quantifier follows by complementation. Nothing
here introduces a hierarchy of extra free variables or interprets a
larger order.
\end{proof}

\begin{proposition}[Local invariance after outer quantification]\label{local}

For every fixed formula of counting depth at most two, there exists a nonnegative integer
exponent \(H\) depending only on the formula (independent of \(D\) and
\(n\)) such that for every integer \(D\ge1\) and every \(n\ge n_0(D)\),
the formula has local data \((\mathcal F,M,\rho,W)\) with integer-affine
\(\mathcal F\), integer modulus \(M\ge1\), integer slope bound
\(B\ge2\), and real \(W\ge\rho>0\) satisfying \[
 \begin{aligned}
 |\mathcal F|&=O_D(\lambda^H),&
 B&=O_D((1+\log\lambda)^H),\\
 \log M&=O_D((1+\log\lambda)^H),&
 \rho&\ge R/O_D((1+\log\lambda)^H),\\
 W&\le O_D(R(1+\log\lambda)^H),
 \end{aligned}
 \tag{5}
\] where all implied constants in \(O_D\) depend only on the formula and
\(D\).

\end{proposition}

\begin{proof}
Starting from Proposition~\ref{gate} on the maximal depth-two gates and top-level
depth-one subformulas, apply Boolean combinations and Lemma~\ref{project} through
the fixed outer first-order syntax tree. Each projection at most squares
\(|\mathcal F|+2\) and the slope cap up to constant factors, divides
\(\rho\) and multiplies \(W\) by constant multiples of \(B\), and
multiplies \(M\) by \(\operatorname{lcm}(1,\ldots,B)\le B!\le B^B\),
adding at most \(B\log B\) to \(\log M\). Because the number of outer
operations is fixed by the formula, every exponent in \(\lambda\) and
\(1+\log\lambda\) comes from fixed-dimensional arrangements, bounded
per-form sparsity, the \(O(\lambda)\) target powers, and finitely many
pairwise projections. Changing \(D\) affects only the implied constants
and the threshold \(n_0(D)\), leaving \(H\) fixed. Choosing \(D\) as a
function of \(H\) in Section~\ref{sec:escape} is therefore non-circular. Finally, for
any fixed formula and fixed \(D\ge1\), since
\(M=\exp(O_D((\log\log n)^H))=n^{o(1)}\) while
\(\rho\ge n/O_D(\lambda^D(1+\log\lambda)^H)\), there is a threshold
\(n_1\ge n_0(D)\) depending on the formula and \(D\) such that
\(M\le\rho\) for all \(n\ge n_1\).

\end{proof}

\section{Separating the first three counting layers}\label{sec:escape}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
Suppose a formula of depth at most two recognizes the perfect squares
in \([n]\) for every \(n\). Take its exponent \(H\) from
Proposition~\ref{local} and set \(D=H+3\).
Consider the squares
\[
 z=x^2,\qquad \sqrt n/2\le x\le 3\sqrt n/4,\quad x\in\mathbb Z.
\]
There are at least \(\sqrt n/5\) such squares for \(n\ge400\), spaced at least \(\sqrt n\) apart.
For any nonconstant form \(az+b\) in \(\mathcal F\), the band
\(|az+b|\le W\) has length at most \(2W\) since \(|a|\ge1\).
Thus the number of candidate squares in the union of these bands is at most
\[
 |\mathcal F|\left(1+\frac{2W}{\sqrt n}\right)
 = O_D\!\left(\lambda^H+\sqrt n\,\lambda^{H-D}(1+\log\lambda)^H\right)
 = o(\sqrt n).
\]
For sufficiently large \(n\) choose a remaining square \(z\).
Every form active there is constant. The move to \(z+M\) respects
the modulus and has length at most \(\rho\).
Since \(M=n^{o(1)}<\sqrt n\) for large \(n\) and \(z\le9n/16\),
the new point is still in the order and lies strictly between \(x^2\)
and \((x+1)^2\). Local invariance gives the same answer at both points,
a contradiction. This proves the lower bound even with addition.
\end{proof}

We finish by proving the other two entries in the table of
Section~1. For each test, the answer at \(z\) is independent of the
order size once \(n>z\).

\begin{corollary}
The least counting depths of the power-of-two test, the power-of-two
binary-length test on positive integers, and the perfect-square test
are respectively one, two and three, with or without addition.
\end{corollary}
\begin{proof}
The first test is \(P_2(z)\) from Section~\ref{s:eq}. A depth-zero
definition even with addition would, after relativizing to \([n]\)
and existentially quantifying \(n>z\) in Presburger arithmetic,
define the powers of two in the natural numbers. This is impossible.
By Presburger elimination, beyond some point only fixed-modulus
congruences can affect a unary formula, whereas the gaps between
successive powers of two grow without bound.

The second test has the depth-two definition
\[
                  C_E p\,\bigl(p\le z\land P_2(p)\bigr).
\]
Indeed, for \(z>0\) the number of such \(p\) is the length of the
binary expansion of \(z\), and at zero the count is zero.

To exclude depth one, write \(n\) and the free positions in binary
on parallel tracks of the same width, least significant bit first,
padding with zeros. Every formula of depth at most one, even with
addition, is recognized on these encodings by a finite automaton.
To see this, use the exact Presburger count from the proof of
Proposition~\ref{normal} for each counting gate. The graph of that
count is a Boolean combination of fixed affine comparisons and
fixed-modulus congruences. These can be read by finite automata.
For example, move negative terms to the opposite side of a comparison,
compute the two sums by bounded carries, and remember the most recent
unequal bit pair. Fixed coefficients bound the number of final carry
bits. Congruences require only the running residue and the current
power of two modulo the modulus. The count fits on an extra track
because it is at most \(n\), and it passes the gate exactly when this
track has a single one. Guessing the track and projecting it out gives
a finite automaton for the gate. Boolean closure and projection of
ordinary quantified tracks, each restricted to values below \(n\),
then give the assertion.

Now take \(n=2^m\) and \(z=2^m-1\) for \(m\ge1\).
The input on tracks \((n,z)\) consists of \(m\) copies of \((0,1)\)
followed by \((1,0)\). A deterministic finite automaton accepts such
inputs for an ultimately periodic set of \(m\), since its state under
iteration of a single letter is eventually periodic. The second test
would accept precisely the powers of two, a contradiction. The last
entry follows from Theorem~\ref{thm:main}.
\end{proof}

Why does the lower bound leave room for the construction of
Section~\ref{s:small}? There \(\exists x\,\Mul(x,x,z)\) already
recognizes squares correctly below the digit cutoff \(B^2\).
For fixed \(D\) and all sufficiently large \(n\), a single exceptional
interval of length \(R=n/\lambda^D\) could cover that entire range,
since \(B^2\le\sqrt n\). The third layer in Section~\ref{s:shift}
lets us use the same small products at every binary scale.

\section*{Acknowledgments}
Mira guided this work. OpenAI models developed the mathematical arguments
and wrote the manuscript. GPT-6.3 Astra reviewed and revised the exposition
of the upper bound. Google's Gemini 4 Neon High reviewed the exposition
and suggested revisions.

\end{document}